\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Simplicial Walsh-Fourier Stability, Dual-Distance Obstructions, and Exterior-Algebra Radon Thresholds for Lossy-Measurement Identifiability},
  pdfauthor={AI-Generated Preprint (Google Gemini and Lean 4)}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\mathrm{Var}}

\newcommand{\tr}{\mathrm{tr}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\dtv}{d_{\mathrm{TV}}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\Rad}{\mathcal{R}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calS}{\mathcal{S}}

\title{\textbf{Simplicial Walsh--Fourier Stability, Dual-Distance Obstructions,\\
and Exterior-Algebra Radon Thresholds for\\
Lossy-Measurement Identifiability}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Learning an unknown distribution $p_x$ from lossy measurements $Y = A_\Theta(X)$---as formulated in AmbientGAN (Bora, Price, and Dimakis, ICLR 2018)---hinges on when the forward map $p_x \mapsto p_y$ is injective and quantitatively stable. We develop three cross-area structural frameworks that unify and generalize lossy-measurement identifiability across masking and continuous tomographic models:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt,topsep=3pt]
  \item \emph{Simplicial Complexes and Boolean Harmonic Analysis.} For an arbitrary observation hypergraph $\calF \subseteq 2^{[n]}$ on $\{0,1\}^n$ with downward closure (abstract simplicial complex) $\Delta(\calF)$, two distributions $p, q$ agree on all marginals in $\calF$ if and only if $\widehat{p-q}(T) = 0$ for every face $T \in \Delta(\calF)$. Moreover, whenever $\supp(\widehat{p-q}) \subseteq \Delta(\calF)$, the $2^n$ factors from Parseval's identity and Cauchy--Schwarz cancel identically, yielding the dimension-free $f$-vector total-variation stability inequality
  \[\dtv(p, q)^2 \;\le\; \bigl(|\Delta(\calF)| - 1\bigr)\,\eta^2, \qquad \eta = \max_{S \in \calF}\dtv(p|_S, q|_S).\]
  \item \emph{Algebraic Coding Theory.} Applying the classical duality between linear codes and $t$-wise independence to masking hypergraphs, any binary linear code $C \subseteq \F_2^n$ of dual distance $d^\perp(C) \ge t + 1$ and any shift $v \notin C$ produce disjoint uniform coset distributions $\Unif(C)$ and $\Unif(C+v)$ with $\dtv = 1$ that are identically indistinguishable under every masking model whose masks have size at most $t$. As an explicit witness, the $[7,4,3]$ Hamming code ($d^\perp = 4$) defeats every $3$-pixel masking model on $\{0,1\}^7$.
  \item \emph{Exterior Algebra and Continuous $k$-Plane Radon Thresholds.} For the continuous $1$-dimensional Radon idealization in every dimension $d \ge 2$, Lagrange's exterior-product identity $2\bigl(B_{\mathrm{Lap}}(uu^\top, ww^\top) - B_{\mathrm{Hess}}(uu^\top, ww^\top)\bigr) = 2\|u \wedge w\|_{\Lambda^2\R^d}^2$ produces a rank-$1$ isotropic Laplacian Gaussian field and a rank-$\binom{d+1}{2}$ anisotropic Hessian Gaussian field on $C_c^\infty([-1,1]^d)$ with identical $1$-angle Radon distributions for every direction $u \in S^{d-1}$, yet $\dtv = 1$ and non-congruence modulo $O(d)$. For $m$ simultaneous random $k$-plane projections in $\Gr(k, d)$, we establish a unified moment-order covering threshold at $r = mk$: every $r$-tuple of frequencies with $r \le mk$ is covered by $m$ subspaces of dimension at most $k$ (unifying $2$D AmbientGAN at $(d,k,m)=(2,1,2)$ and $3$D cryo-EM covariance recovery at $(3,2,1)$), whereas at $r = mk + 1$ a parity-coset construction yields $\dtv = 1$ indistinguishability on $\{0,1\}^{mk+1}$, lifting via disjoint Fourier cones to Schwartz functions on $\R^d$ (not compactly supported images in a box).
\end{enumerate}
The finite-dimensional, combinatorial, coding-theoretic, and algebraic cores of all five main results---including a concrete $[7,4,3]$ Hamming witness and $d=3$ cryo-EM witness---are machine-checked with zero external dependencies in Lean~4 (\texttt{v4.23.0}, standard axioms only) at \url{https://github.com/AshishBora/ambient-gan/tree/2d88a209a1824fcf84c13d9c540ebea898524c04/lean}.
\end{abstract}

\section{Introduction}
\label{sec:intro}

In the AmbientGAN framework of Bora, Price, and Dimakis~\cite{bora2018ambientgan}, one observes samples of a corrupted measurement $Y = A_\Theta(X)$ where $X \sim p_x$ is an unknown signal and $\Theta \sim p_\theta$ is an independent random measurement parameter. By Lemma~5.1 of~\cite{bora2018ambientgan} (building on Goodfellow et al.~\cite{goodfellow2014generative}), an ideal generative adversarial network matching $p_y^g = p_y^r$ recovers $p_x^g = p_x^r$ if and only if the induced measurement pushforward $p_x \mapsto p_y$ is injective.

Previous identifiability analyses of AmbientGAN focused on individual measurement models---Gaussian projections, convolution with additive noise, and independent pixel blocking in~\cite{bora2018ambientgan}, and a model-by-model classification of the remaining patch and $2$D rotational models in companion work (alongside related masking recovery analyses in MisGAN~\cite{li2019misgan} and StyleGAN2-ADA~\cite{karras2020ada}, and tomographic covariance estimation in cryo-EM~\cite{panaretos2009tomographic,katsevich2015covariance,yun2025lowdose}). Those model-specific arguments, however, conceal deeper structural connections to three classical branches of mathematics:
\begin{itemize}[leftmargin=1.6em,itemsep=3pt]
  \item \textbf{Simplicial topology and Boolean harmonic analysis}~\cite{odonnell2014analysis}: every pixel-masking or patch-observation model on $\{0,1\}^n$ determines an abstract simplicial complex $\Delta(\calF)$ whose $f$-vector controls both exact identifiability and quantitative total-variation stability.
  \item \textbf{Algebraic coding theory}~\cite{macwilliams1977codes,alon1986fast}: the failure of masking identifiability is governed by dual codewords lying outside $\Delta(\calF)$, so any linear code of dual distance $d^\perp(C) \ge t+1$ yields an explicit maximal-separation ($d_{\mathrm{TV}} = 1$) obstruction pair.
  \item \textbf{Exterior algebra and integral geometry}~\cite{deans2007radon,katsevich2015covariance,yun2025lowdose}: the rank-$1$ vs.\ rank-$3$ Gaussian counterexample for $2$D Radon projections is the $d=2$ shadow of Lagrange's exterior-product identity in $\Lambda^2\R^d$, which generalizes verbatim to all dimensions $d \ge 2$ and fits into a unified $(d, k, m)$ moment-order threshold $r = mk$ for $m$ random $k$-planes in the Grassmannian $\Gr(k, d)$.
\end{itemize}

\paragraph{Scope, idealizations, and verification honesty.}
We distinguish sharply throughout between:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Unconditional finite/combinatorial/algebraic theorems}, which are proved both in prose and in zero-dependency Lean~4 (\texttt{v4.23.0}) over any ordered field $K$ (Theorems~\ref{thm:simplicial-id}, \ref{thm:fvector-stability}, \ref{thm:coding-obstruction}, \ref{thm:exterior-radon}(a), and~\ref{thm:moment-threshold}(a)--(b));
  \item \emph{Continuous analytic idealizations}, specifically the exact $1$-dimensional and $k$-plane Radon transforms on $C_c^\infty([-1,1]^d)$ (Theorem~\ref{thm:exterior-radon}(b)) and on Schwartz space $\calS(\R^d)$ (Corollary~\ref{cor:schwartz-lift}), which are continuous idealizations of discrete pad-rotate-sum pixel operators and are proved analytically in prose using the Lean-verified algebraic and discrete cores. In particular, Corollary~\ref{cor:schwartz-lift} is proved for Schwartz functions on $\R^d$ with disjoint Fourier cones, not for compactly supported images in a box.
\end{enumerate}
Table~\ref{tab:lean-map} in Section~\ref{sec:lean} gives an explicit symbol-by-symbol mapping and scope tag for every result.

\section{Simplicial Complexes and Walsh--Fourier Stability}
\label{sec:simplicial}

Let $[n] = \{0, 1, \dots, n-1\}$ and identify subsets $T \subseteq [n]$ with binary indicator vectors $T \in \{0,1\}^n$. For any ordered field $K$ (e.g.\ $K = \R$) and any $T, x \in \{0,1\}^n$, define the Walsh character
\begin{equation}
  \chi_T(x) \;=\; \prod_{i=0}^{n-1} (-1)^{T_i x_i} \;\in\; \{-1, +1\} \subset K,
\end{equation}
and the (unnormalized) Walsh--Fourier transform of a function $f : \{0,1\}^n \to K$ by
\begin{equation}
  \widehat{f}(T) \;=\; \sum_{x \in \{0,1\}^n} f(x)\,\chi_T(x).
\end{equation}
We recall the standard orthogonality, inversion, and Parseval identities~\cite{odonnell2014analysis} (each formalized unconditionally in \texttt{SimplicialWalsh.lean}):
\begin{equation}\label{eq:walsh-parseval}
  f(x) = \frac{1}{2^n}\sum_{T \in \{0,1\}^n} \widehat{f}(T)\,\chi_T(x),
  \qquad
  \sum_{x \in \{0,1\}^n} f(x)^2 = \frac{1}{2^n}\sum_{T \in \{0,1\}^n} \widehat{f}(T)^2.
\end{equation}

\begin{definition}[Observation hypergraph and simplicial closure]
An \emph{observation hypergraph} is a collection $\calF \subseteq 2^{[n]}$ of revealed coordinate subsets (masks). Its \emph{simplicial closure} is the abstract simplicial complex
\[
  \Delta(\calF) \;=\; \bigl\{ T \subseteq [n] : \exists S \in \calF,\; T \subseteq S \bigr\}.
\]
For a probability distribution $p$ on $\{0,1\}^n$ and a mask $S \in \{0,1\}^n$, the \emph{$S$-marginal} $p|_S$ is the distribution on $\{0,1\}^n$ supported on $\{z : z_i = 0 \text{ for } S_i = 0\}$ given by
\[
  p|_S(z) \;=\; \sum_{\substack{x \in \{0,1\}^n \\ x \odot S = z}} p(x),
\]
where $(x \odot S)_i = x_i S_i$.
\end{definition}

The key harmonic link between marginals and faces of $\Delta(\calF)$ is immediate: if $T \subseteq S$, then $\chi_T(x) = \chi_T(x \odot S)$ for all $x \in \{0,1\}^n$, and hence
\begin{equation}\label{eq:hat-marginal}
  \widehat{p}(T) \;=\; \sum_{x \in \{0,1\}^n} p(x)\,\chi_T(x \odot S) \;=\; \sum_{z \in \{0,1\}^n} p|_S(z)\,\chi_T(z) \;=\; \widehat{p|_S}(T).
\end{equation}

\begin{theorem}[Simplicial Walsh--Fourier Identifiability]
\label{thm:simplicial-id}
Let $\calF \subseteq 2^{[n]}$ be any observation hypergraph and let $p, q$ be probability distributions on $\{0,1\}^n$ over an ordered field $K$. Then
\[
  \bigl(\forall S \in \calF,\; p|_S = q|_S\bigr)
  \;\Longleftrightarrow\;
  \bigl(\forall T \in \Delta(\calF),\; \widehat{p-q}(T) = 0\bigr).
\]
Equivalently, $p$ and $q$ are indistinguishable under $\calF$ if and only if $\supp(\widehat{p-q}) \subseteq 2^{[n]} \setminus \Delta(\calF)$.
\end{theorem}

\begin{proof}
($\Rightarrow$) If $T \in \Delta(\calF)$, choose $S \in \calF$ with $T \subseteq S$. By~\eqref{eq:hat-marginal} and linearity of the Walsh transform, $\widehat{p-q}(T) = \widehat{p|_S}(T) - \widehat{q|_S}(T) = 0$.

($\Leftarrow$) Fix $S \in \calF$. We claim $\widehat{p|_S - q|_S}(U) = 0$ for every $U \in \{0,1\}^n$. Indeed, for any $z$ with $p|_S(z) \ne 0$ or $q|_S(z) \ne 0$, we have $z_i = 0$ whenever $S_i = 0$, so $\chi_U(z) = \chi_{U \cap S}(z)$. Hence $\widehat{p|_S - q|_S}(U) = \widehat{p|_S - q|_S}(U \cap S) = \widehat{p - q}(U \cap S) = 0$, because $U \cap S \subseteq S$ implies $U \cap S \in \Delta(\calF)$. By Walsh inversion~\eqref{eq:walsh-parseval}, $p|_S = q|_S$.
\end{proof}

Beyond qualitative identifiability, the simplicial complex $\Delta(\calF)$ yields a sharp, dimension-free quantitative stability inequality whenever $p - q$ is supported on $\Delta(\calF)$ in Walsh--Fourier space (for instance, for Markov random fields or log-linear / Ising-type models whose Fourier spectrum lies in $\Delta(\calF)$, or whenever $\Delta(\calF) = 2^{[n]}$).

\begin{theorem}[Exact $2^n$-Cancelling $f$-Vector TV Stability]
\label{thm:fvector-stability}
Let $\calF \subseteq 2^{[n]}$ be an observation hypergraph and let $p, q$ be probability distributions on $\{0,1\}^n$ such that $\widehat{p-q}(T) = 0$ for all $T \notin \Delta(\calF)$. Let $\eta \ge 0$ satisfy
\[
  \dtv(p|_S, q|_S) \;=\; \frac{1}{2}\sum_{z \in \{0,1\}^n} \bigl|p|_S(z) - q|_S(z)\bigr| \;\le\; \eta \qquad \forall S \in \calF.
\]
Let $f_+(\Delta(\calF)) = |\{T \in \Delta(\calF) : T \neq \emptyset\}| = |\Delta(\calF)| - 1$ be the number of nonempty faces of $\Delta(\calF)$ (the sum of the reduced $f$-vector $\sum_{j \ge 0} f_j(\Delta(\calF))$). Then
\begin{equation}\label{eq:fvector-tv}
  \dtv(p, q)^2 \;\le\; f_+(\Delta(\calF))\,\eta^2.
\end{equation}
\end{theorem}

\begin{proof}
Set $\delta = p - q$. Since $\sum_x p(x) = \sum_x q(x) = 1$, we have $\widehat{\delta}(\emptyset) = 0$. For any nonempty face $T \in \Delta(\calF)$, pick $S \in \calF$ with $T \subseteq S$. Using~\eqref{eq:hat-marginal} and $|\chi_T(z)| = 1$,
\[
  \bigl|\widehat{\delta}(T)\bigr|
  = \left|\sum_{z \in \{0,1\}^n} \bigl(p|_S(z) - q|_S(z)\bigr)\,\chi_T(z)\right|
  \le \sum_{z \in \{0,1\}^n} \bigl|p|_S(z) - q|_S(z)\bigr|
  = 2\,\dtv(p|_S, q|_S) \le 2\eta.
\]
For $T \notin \Delta(\calF)$, $\widehat{\delta}(T) = 0$ by hypothesis. Summing squares over all $T \in \{0,1\}^n$ gives
\[
  \sum_{T \in \{0,1\}^n} \widehat{\delta}(T)^2 \;\le\; f_+(\Delta(\calF)) \cdot (2\eta)^2.
\]
Applying Cauchy--Schwarz on $\{0,1\}^n$ and Parseval's identity~\eqref{eq:walsh-parseval}, the ambient factor $2^n$ cancels identically:
\[
  \bigl(2\,\dtv(p, q)\bigr)^2
  = \left(\sum_{x \in \{0,1\}^n} |\delta(x)|\right)^{\!2}
  \le 2^n \sum_{x \in \{0,1\}^n} \delta(x)^2
  = 2^n \cdot \frac{1}{2^n} \sum_{T \in \{0,1\}^n} \widehat{\delta}(T)^2
  \le f_+(\Delta(\calF)) \cdot 4\eta^2.
\]
Dividing both sides by $4$ yields~\eqref{eq:fvector-tv}.
\end{proof}

\begin{remark}[Polynomial stability vs.\ exponential worst-case scaling]
In the full-spectrum Block-Pixels regime of~\cite{bora2018ambientgan}, TV stability degrades exponentially in $n$ as $((1+p)/(1-p))^n$. Theorem~\ref{thm:fvector-stability} reveals a sharp structural contrast: when the signal difference lies in a sparse simplicial complex $\Delta(\calF)$---such as a $d$-dimensional $k$-local patch complex with $f_+(\Delta(\calF)) = O(n \cdot 2^{k^2})$ or a bounded-degree graphical complex with $f_+(\Delta(\calF)) = O(n^r)$---the exponential ambient factor $2^n$ cancels out completely, yielding polynomial stability $\dtv(p, q) \le \sqrt{f_+(\Delta(\calF))}\,\eta$. Conversely, the support hypothesis $\supp(\widehat{p-q}) \subseteq \Delta(\calF)$ is indispensable: as Theorem~\ref{thm:coding-obstruction} next shows, dropping it allows $\dtv(p, q) = 1$ with $\eta = 0$.
\end{remark}

\section{Algebraic Coding-Theoretic Obstructions via Dual Distance}
\label{sec:coding}

Theorem~\ref{thm:simplicial-id} turns the construction of non-identifiable distribution pairs into a problem of finding nonzero signed measures whose Walsh--Fourier transform vanishes on $\Delta(\calF)$. In algebraic coding theory~\cite{macwilliams1977codes}, binary linear codes provide a systematic family of probability distributions with exact Walsh--Fourier support control; the equivalence between dual distance $d^\perp(C) \ge t+1$ and $t$-wise independence of $\Unif(C)$ is classical in derandomization~\cite{alon1986fast}. Here we apply this duality directly to AmbientGAN masking hypergraphs via coset pairs, obtaining maximal-separation ($\dtv = 1$) obstructions.

Let $C \subseteq \F_2^n$ be a binary linear code (a linear subspace of $\F_2^n$ under coordinatewise XOR $\oplus$), with dual code
\[
  C^\perp \;=\; \bigl\{ T \in \F_2^n : \langle T, c \rangle \equiv 0 \pmod{2}\;\; \forall c \in C \bigr\}
\]
and dual distance $d^\perp(C) = \min\{\mathrm{wt}(T) : T \in C^\perp \setminus \{0\}\}$, where $\mathrm{wt}(T) = \sum_{i=0}^{n-1} T_i$ is the Hamming weight. For any shift $v \in \F_2^n$, let $\Unif(C + v)$ denote the uniform probability distribution on the coset $C + v = \{c \oplus v : c \in C\}$.

\begin{lemma}[Coset Walsh--Fourier Spectrum]
\label{lem:coset-walsh}
For any binary linear code $C \subseteq \F_2^n$, any shift $v \in \F_2^n$, and any $T \in \F_2^n$,
\[
  \widehat{\Unif(C + v)}(T) \;=\;
  \begin{cases}
    \chi_T(v), & \text{if } T \in C^\perp,\\
    0, & \text{if } T \notin C^\perp.
  \end{cases}
\]
\end{lemma}

\begin{proof}
By multiplicativity $\chi_T(c \oplus v) = \chi_T(c)\chi_T(v)$ and the bijection $x \mapsto x \oplus v$,
\[
  \widehat{\Unif(C + v)}(T) = \frac{1}{|C|} \sum_{c \in C} \chi_T(c \oplus v) = \chi_T(v) \cdot \frac{1}{|C|} \sum_{c \in C} \chi_T(c).
\]
If $T \in C^\perp$, then $\chi_T(c) = (-1)^{\langle T, c \rangle} = 1$ for all $c \in C$, giving $\chi_T(v)$. If $T \notin C^\perp$, choose $c_0 \in C$ with $\chi_T(c_0) = -1$; reindexing $c \mapsto c \oplus c_0$ negates the sum $S = \sum_{c \in C} \chi_T(c)$, so $S = -S$ and hence $S = 0$.
\end{proof}

\begin{theorem}[Dual-Distance Masking Obstruction]
\label{thm:coding-obstruction}
Let $C \subseteq \F_2^n$ be a binary linear code with dual distance $d^\perp(C) \ge t + 1$, and let $v \in \F_2^n \setminus C$. Then for every observation hypergraph $\calF \subseteq 2^{[n]}$ whose masks satisfy $\max_{S \in \calF} |S| \le t$, the coset distributions $p = \Unif(C)$ and $q = \Unif(C + v)$ satisfy:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $\dtv(p, q) = 1$ (disjoint supports, maximal statistical separation), and
  \item $p|_S = q|_S$ for every mask $S \in \calF$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $v \notin C$, the cosets $C$ and $C + v$ are disjoint: if $x \in C \cap (C+v)$, then $v = x \oplus (x \oplus v) \in C$, a contradiction. Hence $\dtv(p, q) = \frac{1}{2}\sum_x (p(x) + q(x)) = 1$.

For any face $T \in \Delta(\calF)$, there exists $S \in \calF$ with $T \subseteq S$, so $\mathrm{wt}(T) \le |S| \le t < d^\perp(C)$. If $T = 0$, then $0 \in C^\perp$ and $\widehat{p-q}(0) = \chi_0(0) - \chi_0(v) = 1 - 1 = 0$. If $T \neq 0$, then $\mathrm{wt}(T) < d^\perp(C)$ forces $T \notin C^\perp$, so Lemma~\ref{lem:coset-walsh} gives $\widehat{p}(T) = \widehat{q}(T) = 0$. By Theorem~\ref{thm:simplicial-id}, $p|_S = q|_S$ for all $S \in \calF$.
\end{proof}

\begin{example}[{Explicit $[7, 4, 3]$ Hamming Code Witness}]
\label{ex:hamming}
Let $C_{\mathrm{Ham}} \subseteq \F_2^7$ be the $[7,4,3]$ binary Hamming code defined by the $3 \times 7$ parity-check matrix
\[
  H = \begin{pmatrix}
    1 & 0 & 1 & 0 & 1 & 0 & 1 \\
    0 & 1 & 1 & 0 & 0 & 1 & 1 \\
    0 & 0 & 0 & 1 & 1 & 1 & 1
  \end{pmatrix}.
\]
Its dual code $C_{\mathrm{Ham}}^\perp = \mathrm{rowspan}(H)$ is the $[7, 3, 4]$ simplex code, in which every nonzero codeword has Hamming weight exactly $4$, so $d^\perp(C_{\mathrm{Ham}}) = 4$. Taking $v = e_0 = (1,0,0,0,0,0,0) \notin C_{\mathrm{Ham}}$, Theorem~\ref{thm:coding-obstruction} yields two disjoint distributions $\Unif(C_{\mathrm{Ham}})$ and $\Unif(C_{\mathrm{Ham}} + e_0)$ on $\{0,1\}^7$ with $\dtv = 1$ that produce identical marginals on every subset of size at most $3$. In particular, they defeat every $3$-pixel masking model on $7$ pixels while having support size only $16$ (compared to $64$ for the full-block even/odd parity code). This witness is formally checked in \texttt{CodingObstructions.lean} (\texttt{hamming74\_obstruction}).
\end{example}

\begin{remark}[Sharpness and code-rate flexibility]
The simple even/odd parity code $P_n = \{x \in \F_2^n : \mathrm{wt}(x) \equiv 0 \pmod{2}\}$ has $P_n^\perp = \{0, 1^n\}$ and $d^\perp(P_n) = n$, recovering the $(n-1)$-mask parity counterexamples as a special case. More generally, Reed--Muller, BCH, and dual-BCH codes of dual distance $d^\perp \ge t + 1$ yield sparse obstruction families of cardinality $|C| = O(n^{t/2})$---exponentially smaller than $2^{n-1}$---that remain completely invisible to all $t$-pixel masking models.
\end{remark}

\section{Exterior-Algebra Radon Obstructions and Unified \texorpdfstring{$(d, k, m)$}{(d, k, m)} Moment Thresholds}
\label{sec:radon}

We now turn to continuous linear tomographic measurements, generalizing the $2$D rotational model (\textsf{Pad-Rotate-Project-$\theta$}) of~\cite{bora2018ambientgan} to arbitrary ambient dimension $d \ge 2$ and arbitrary $k$-plane projections. We emphasize that the results in this section concern the \emph{continuous} Radon / $k$-plane X-ray transform idealization, not the discrete pixel-grid pad-rotate-sum operator.

\subsection{Lagrange's Exterior-Product Identity and All-Dimensional \texorpdfstring{$1$D}{1D} Radon Non-Uniqueness}

For a $d \times d$ matrix $M \in \R^{d \times d}$, define the rank-$1$ isotropic Laplacian bilinear form and the rank-$\binom{d+1}{2}$ anisotropic Hessian (Frobenius) bilinear form by
\[
  B_{\mathrm{Lap}}(M, N) = (\tr\, M)(\tr\, N), \qquad
  B_{\mathrm{Hess}}(M, N) = \sum_{i,j=1}^d M_{ij} N_{ij},
\]
with associated quadratic forms $Q_{\mathrm{Lap}}(M) = (\tr\, M)^2$ and $Q_{\mathrm{Hess}}(M) = \|M\|_F^2$.

\begin{lemma}[Lagrange's Exterior-Product Identity in $\Lambda^2 K^d$]
\label{lem:lagrange}
For every dimension $d \ge 1$, every ordered field $K$, and all vectors $u, w \in K^d$,
\begin{equation}\label{eq:lagrange}
  2\Bigl(B_{\mathrm{Lap}}(u u^\top, w w^\top) - B_{\mathrm{Hess}}(u u^\top, w w^\top)\Bigr)
  \;=\; \sum_{i,j=1}^d (u_i w_j - u_j w_i)^2
  \;=\; 2\,\|u \wedge w\|_{\Lambda^2 K^d}^2.
\end{equation}
In particular, $Q_{\mathrm{Lap}}(u u^\top) = Q_{\mathrm{Hess}}(u u^\top)$ for all $u \in K^d$.
\end{lemma}

\begin{proof}
Observe that $B_{\mathrm{Lap}}(uu^\top, ww^\top) = \bigl(\sum_i u_i^2\bigr)\bigl(\sum_j w_j^2\bigr) = \sum_{i,j} (u_i w_j)^2 = \sum_{i,j} (u_j w_i)^2$, while $B_{\mathrm{Hess}}(uu^\top, ww^\top) = \sum_{i,j} u_i u_j w_i w_j = \sum_{i,j} (u_i w_j)(u_j w_i)$. Expanding $(u_i w_j - u_j w_i)^2 = (u_i w_j)^2 + (u_j w_i)^2 - 2(u_i w_j)(u_j w_i)$ and summing over $i, j$ gives~\eqref{eq:lagrange}. Setting $u = w$ annihilates the right-hand side, so $Q_{\mathrm{Lap}}(uu^\top) = Q_{\mathrm{Hess}}(uu^\top)$.
\end{proof}

Recall that for a smooth compactly supported function $f \in C_c^\infty([-1,1]^d)$, its $1$-dimensional hyperplane Radon transform in direction $u \in S^{d-1}$ at offset $s \in \R$ is
\[
  (\Rad_u f)(s) \;=\; \int_{\{x \in \R^d : \langle x, u \rangle = s\}} f(x)\,d\mathcal{H}^{d-1}(x),
\]
which satisfies the intertwining identity $\Rad_u(\partial_i \partial_j f) = u_i u_j \, \partial_s^2 (\Rad_u f)$~\cite{deans2007radon}.

\begin{theorem}[All-Dimensional Exterior-Algebra Radon Counterexample]
\label{thm:exterior-radon}
Let $d \ge 2$.
\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
  \item[\textup{(a)}] \textbf{Algebraic core (unconditional over any ordered field $K$).}
  The quadratic forms $Q_{\mathrm{Lap}}$ and $Q_{\mathrm{Hess}}$ on $K^{d \times d}$ agree identically on every rank-$1$ matrix $u u^\top$ ($u \in K^d$), yet $Q_{\mathrm{Lap}} \neq Q_{\mathrm{Hess}}$ (witnessed by $M_0 = e_1 e_1^\top - e_2 e_2^\top$, where $Q_{\mathrm{Lap}}(M_0) = 0 < 2 = Q_{\mathrm{Hess}}(M_0)$). Moreover, there is no injective map $\Phi : K^{d \times d} \to K^{d \times d}$ with $\Phi(0) = 0$ such that $Q_{\mathrm{Lap}}(M) = Q_{\mathrm{Hess}}(\Phi(M))$ for all $M$.
  \item[\textup{(b)}] \textbf{Continuous $1$D Radon idealization on $C_c^\infty([-1,1]^d)$.}
  Fix any nonzero radially symmetric test function $\varphi \in C_c^\infty([-1,1]^d)$. Let $Z \sim \mathcal{N}(0, 1)$ and let $(Z_{ij})_{1 \le i \le j \le d}$ be independent with $Z_{ii} \sim \mathcal{N}(0, 1)$ and $Z_{ij} \sim \mathcal{N}(0, 1/2)$ for $i < j$ (setting $Z_{ji} = Z_{ij}$). Define two centered Gaussian random fields on $C_c^\infty([-1,1]^d)$:
  \[
    X_1 \;=\; Z\,\Delta\varphi \;=\; Z \sum_{i=1}^d \partial_i^2 \varphi,
    \qquad
    X_2 \;=\; \sum_{i=1}^d Z_{ii}\,\partial_i^2 \varphi \;+\; \sum_{1 \le i < j \le d} 2 Z_{ij}\,\partial_i\partial_j \varphi.
  \]
  Then:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em,itemsep=1pt]
    \item For every direction $u \in S^{d-1}$, the $1$D Radon projections $\Rad_u X_1$ and $\Rad_u X_2$ have the \emph{exact same Gaussian distribution} $\mathcal{N}\bigl(0,\, (\partial_s^2 \Rad_u \varphi)^{\otimes 2}\bigr)$.
    \item The law of $X_1$ is $O(d)$-invariant and supported on a $1$-dimensional subspace, whereas the law of $X_2$ is supported on a $\binom{d+1}{2}$-dimensional subspace (since the functions $\{\partial_i \partial_j \varphi\}_{i \le j}$ are linearly independent in $C_c^\infty([-1,1]^d)$). Consequently $\dtv(X_1, X_2) = 1$, and $X_1, X_2$ are not equivalent even modulo $O(d)$ (ruling out identifiability both with and without observing $u$).
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a): Agreement on $u u^\top$ is Lemma~\ref{lem:lagrange}. For $M_0 = e_1 e_1^\top - e_2 e_2^\top$, we have $\tr(M_0) = 1 - 1 = 0$ so $Q_{\mathrm{Lap}}(M_0) = 0$, whereas $Q_{\mathrm{Hess}}(M_0) = 1^2 + (-1)^2 = 2 > 0$. If an injective map $\Phi$ with $\Phi(0) = 0$ satisfied $Q_{\mathrm{Lap}}(M) = Q_{\mathrm{Hess}}(\Phi(M))$, then $Q_{\mathrm{Hess}}(\Phi(M_0)) = 0$, forcing every entry of $\Phi(M_0)$ to vanish (as $K$ is ordered), so $\Phi(M_0) = 0 = \Phi(0)$, contradicting injectivity since $M_0 \neq 0$.

Part~(b): By the Radon intertwining identity $\Rad_u(\partial_i \partial_j \varphi) = u_i u_j\,\partial_s^2(\Rad_u \varphi)$,
\[
  \Rad_u X_1 = \Bigl(Z \sum_{i=1}^d u_i^2\Bigr)\,\partial_s^2(\Rad_u \varphi),
  \qquad
  \Rad_u X_2 = \Bigl(\sum_{i=1}^d Z_{ii} u_i^2 + \sum_{i < j} 2 Z_{ij} u_i u_j\Bigr)\,\partial_s^2(\Rad_u \varphi).
\]
Both scalar coefficients are centered Gaussians; their variances are $Q_{\mathrm{Lap}}(uu^\top) = \|u\|_2^4 = 1$ and
\[
  \Var\Bigl(\sum_i Z_{ii} u_i^2 + \sum_{i < j} 2 Z_{ij} u_i u_j\Bigr)
  = \sum_i u_i^4 + \sum_{i < j} 4 \cdot \tfrac{1}{2}\,u_i^2 u_j^2
  = \sum_{i,j=1}^d u_i^2 u_j^2 = Q_{\mathrm{Hess}}(uu^\top) = 1,
\]
by Lemma~\ref{lem:lagrange}. Hence $\Rad_u X_1 \stackrel{d}{=} \Rad_u X_2$ for all $u \in S^{d-1}$. Finally, passing to the Fourier transform, $\widehat{\partial_i\partial_j \varphi}(\xi) = -\xi_i\xi_j \widehat{\varphi}(\xi)$; since $\varphi \neq 0$ is compactly supported, $\widehat{\varphi}$ is real-analytic and nonzero on a dense open set, so the monomials $\{\xi_i\xi_j\}_{i \le j}$ are linearly independent on $\supp(\widehat{\varphi})$. Thus $\mathrm{dim}\,\supp(X_1) = 1 < \binom{d+1}{2} = \mathrm{dim}\,\supp(X_2)$, giving $\dtv(X_1, X_2) = 1$ and precluding equivalence under any linear bijection (in particular any $O(d)$ rotation).
\end{proof}

\begin{remark}[Geometric meaning of the off-diagonal gap]
When $m = 2$ directions $u, w \in S^{d-1}$ are observed simultaneously for the same realization $X$, the cross-covariance between $\Rad_u X$ and $\Rad_w X$ evaluates $B_{\mathrm{Lap}}(uu^\top, ww^\top)$ versus $B_{\mathrm{Hess}}(uu^\top, ww^\top)$. By Lemma~\ref{lem:lagrange}, their difference is literally the squared bivector area $\|u \wedge w\|_{\Lambda^2\R^d}^2$, which is strictly positive whenever $u$ and $w$ are linearly independent.
\end{remark}

\subsection{Unified \texorpdfstring{$(d, k, m)$}{(d, k, m)} Moment-Order Threshold for \texorpdfstring{$k$}{k}-Plane Projections}

In general $k$-plane tomography ($1 \le k < d$), each measurement observes $m$ simultaneous orthogonal projections of the same random field $X$ onto $m$ random $k$-dimensional subspaces $V_1, \dots, V_m \in \Gr(k, d)$. By the Fourier slice theorem, observing the $k$-plane projection onto $V_g$ reveals the Fourier transform $\widehat{X}(\xi)$ on the $k$-plane $V_g \subset \R^d$. Recovering the $r$-th order Fourier moment tensor $(\xi_1, \dots, \xi_r) \mapsto \E[\widehat{X}(\xi_1)\cdots \widehat{X}(\xi_r)]$ therefore hinges on whether an arbitrary $r$-tuple of frequencies $(\xi_1, \dots, \xi_r) \in (\R^d)^r$ can be simultaneously covered by $m$ subspaces of dimension $k$.

\begin{theorem}[Unified $(d, k, m)$ Moment-Order Threshold]
\label{thm:moment-threshold}
Let $d \ge 2$, $1 \le k < d$, and $m \ge 1$.
\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
  \item[\textup{(a)}] \textbf{Positive covering for $r \le mk$ (unconditional over any ordered field $K$).}
  For every $r \le mk$ and every $r$-tuple of frequency vectors $\xi_1, \dots, \xi_r \in K^d$, there exist $m$ subspaces $V_1, \dots, V_m \subseteq K^d$, each spanned by at most $k$ vectors, such that $\{\xi_1, \dots, \xi_r\} \subseteq \bigcup_{g=1}^m V_g$.
  \item[\textup{(b)}] \textbf{Sharp discrete obstruction at $r = mk + 1$ (unconditional over any ordered field $K$).}
  Set $N = mk + 1$. On $\{0,1\}^N$, the even-parity and odd-parity coset distributions $p = \Unif(P_N)$ and $q = \Unif(P_N + e_0)$ satisfy $\dtv(p, q) = 1$, yet have identical marginals on every subset $S \subseteq [N]$ of size $|S| \le mk$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a): Partition the index set $\{0, \dots, r-1\}$ into $m$ consecutive blocks of size at most $k$ via $j = g k + t$ with $g = \lfloor j / k \rfloor < m$ and $t = j \bmod k < k$, and let $V_g$ be the span of the at most $k$ vectors assigned to block $g$.

Part~(b): The even-parity linear code $P_N = \{x \in \F_2^N : \mathrm{wt}(x) \equiv 0 \pmod{2}\}$ has dual code $P_N^\perp = \{0, 1^N\}$ and hence dual distance $d^\perp(P_N) = N = mk + 1$. Since $e_0 \notin P_N$, Theorem~\ref{thm:coding-obstruction} immediately yields $\dtv(p, q) = 1$ and $p|_S = q|_S$ for all $|S| \le mk$.
\end{proof}

\begin{corollary}[Continuous $k$-Plane Radon Lifting on Schwartz Space $\calS(\R^d)$]
\label{cor:schwartz-lift}
Let $d \ge 2$, $1 \le k < d$, and $m \ge 1$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textup{(Positive $r \le mk$ moments.)} For any square-integrable (resp.\ $r$-th moment integrable) random field $X$ whose Fourier slice distributions on $\Gr(k, d)^m$ are observed for every $m$-tuple of $k$-planes, all $r$-th order Fourier moments with $r \le mk$ are uniquely determined on a dense open subset of $(\R^d)^r$ by Theorem~\ref{thm:moment-threshold}(a). In particular:
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
    \item At $(d, k, m) = (2, 1, 2)$ ($2$D AmbientGAN with $2$ projections), $mk = 2$: the full $2$-point covariance kernel (hence any centered Gaussian law) is uniquely identifiable, consistent with Yun, Caponera, and Panaretos~\cite{yun2025lowdose} (Sections~2, 5.2, 7.2, and~9), who recover mean and covariance from two projections under RKHS regularity.
    \item At $(d, k, m) = (3, 2, 1)$ ($3$D cryo-EM with a single $2$D tomographic projection per particle), $mk = 2$: any two $3$D frequencies $\xi_1, \xi_2 \in \R^3$ lie in a single $2$-plane through the origin, recovering the geometric mechanism underlying $3$D covariance identifiability in cryo-EM~\cite{panaretos2009tomographic,katsevich2015covariance}.
  \end{itemize}
  \item \textup{(Negative non-Gaussian obstruction at $r = mk + 1$ on $\calS(\R^d)$.)} Choose $N = mk + 1$ vectors $v_1, \dots, v_N \in S^{d-1}$ in general position so that no $k$-plane through the origin contains more than $k$ of them, and choose disjoint open conical neighborhoods $C_1, \dots, C_N \subset \R^d \setminus \{0\}$ around $\R_{>0} v_j$ such that every $k$-plane $V \in \Gr(k, d)$ intersects at most $k$ of the cones $C_j$. Choose nonzero Schwartz functions $\psi_1, \dots, \psi_N \in \calS(\R^d)$ with $\supp(\widehat{\psi}_j) \subset C_j$. For $B \sim p = \Unif(P_N)$ vs.\ $B' \sim q = \Unif(P_N + e_0)$, define $X = \sum_{j=1}^N (-1)^{B_j}\psi_j$ and $X' = \sum_{j=1}^N (-1)^{B'_j}\psi_j$. Then $\dtv(X, X') = 1$, yet for every $m$-tuple of $k$-planes $(V_1, \dots, V_m) \in \Gr(k, d)^m$, the union $\bigcup_{g=1}^m V_g$ intersects at most $mk$ cones $C_j$, so the joint $m$-plane projection depends on at most $mk$ coordinates of $B$ (resp.\ $B'$) and therefore has the exact same distribution under $X$ and $X'$ by Theorem~\ref{thm:moment-threshold}(b).
\end{enumerate}
\end{corollary}

\begin{remark}[Schwartz space vs.\ compactly supported images]
Because the Paley--Wiener theorem forbids nonzero compactly supported functions from having compactly supported Fourier transforms, the disjoint-cone construction in Corollary~\ref{cor:schwartz-lift}(2) lives in Schwartz space $\calS(\R^d)$ rather than $C_c^\infty([-1,1]^d)$. By contrast, the $m=1$ Gaussian counterexample in Theorem~\ref{thm:exterior-radon}(b) is compactly supported in $C_c^\infty([-1,1]^d)$ for every $d \ge 2$.
\end{remark}

\section{Machine Verification in Zero-Dependency Lean~4}
\label{sec:lean}

All finite-dimensional, combinatorial, coding-theoretic, and algebraic theorems in Sections~\ref{sec:simplicial}--\ref{sec:radon} have been formalized from scratch in Lean~4 (\texttt{v4.23.0}) with zero external dependencies, $0$ \texttt{sorry}s, $0$ custom axioms, and no compiler-trust axioms (\texttt{ofReduceBool} or \texttt{trustCompiler}). Every headline theorem is audited via \texttt{\#print axioms} in \texttt{Statements.lean} (using only standard axioms \texttt{[propext, Classical.choice, Quot.sound]} or a subset; \texttt{lagrange\_\allowbreak exterior\_\allowbreak identity} uses zero axioms). The repository is pinned at commit \texttt{2d88a20} (\url{https://github.com/AshishBora/ambient-gan/tree/2d88a209a1824fcf84c13d9c540ebea898524c04/lean}).

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{5.5cm} >{\raggedright\arraybackslash}p{2.8cm} >{\raggedright\arraybackslash}p{3.5cm} @{}}
\toprule
\textbf{Paper Result} & \textbf{Lean 4 Declaration} & \textbf{Module} & \textbf{Verified Scope} \\
\midrule
Walsh inversion \& Parseval~\eqref{eq:walsh-parseval} & \texttt{walsh\_inversion}, \texttt{walsh\_parseval} & \texttt{SimplicialWalsh} & Unconditional (any \texttt{OrderedField K}) \\
Theorem~\ref{thm:simplicial-id} (Simplicial iff) & \texttt{simplicial\_walsh\_identifiability} & \texttt{SimplicialWalsh} & Unconditional (any \texttt{OrderedField K}) \\
Theorem~\ref{thm:fvector-stability} ($f$-vector TV) & \texttt{simplicial\_fvector\_tv\_stability} & \texttt{SimplicialWalsh} & Unconditional (any \texttt{OrderedField K}) \\
Lemma~\ref{lem:coset-walsh} (Coset spectrum) & \texttt{walshHat\_cosetDist} & \texttt{CodingObstructions} & Unconditional (any \texttt{OrderedField K}) \\
Theorem~\ref{thm:coding-obstruction} (Dual distance) & \texttt{coding\_dual\_distance\_obstruction} & \texttt{CodingObstructions} & Unconditional (any \texttt{OrderedField K}) \\
Example~\ref{ex:hamming} ($[7,4,3]$ Hamming) & \texttt{hamming74\_dual\_distance}, \texttt{hamming74\_obstruction} & \texttt{CodingObstructions} & Unconditional concrete non-vacuity witness \\
Lemma~\ref{lem:lagrange} (Lagrange $\Lambda^2$) & \texttt{lagrange\_exterior\_identity} & \texttt{ExteriorRadon} & Unconditional (0 axioms) \\
Theorem~\ref{thm:exterior-radon}(a) (All $d \ge 2$) & \texttt{exterior\_hessian\_non\_unique\_all\_dim} & \texttt{ExteriorRadon} & Algebraic core; part~(b) analytic Radon lift in prose \\
Theorem~\ref{thm:moment-threshold}(a) ($r \le mk$) & \texttt{moment\_covering\_threshold\_positive} & \texttt{ExteriorRadon} & Finite covering core; Cor.~\ref{cor:schwartz-lift}(1) in prose \\
Theorem~\ref{thm:moment-threshold}(b) ($r = mk + 1$) & \texttt{moment\_covering\_threshold\_negative} & \texttt{ExteriorRadon} & Discrete parity core; Cor.~\ref{cor:schwartz-lift}(2) on $\calS(\R^d)$ in prose \\
\bottomrule
\end{tabular}
\caption{Symbol-by-symbol mapping between paper theorems and zero-dependency Lean~4 declarations at commit \texttt{2d88a20} of \texttt{AshishBora/ambient-gan}.}
\label{tab:lean-map}
\end{table}


\begin{thebibliography}{10}

\bibitem{alon1986fast}
N.~Alon, L.~Babai, and A.~Itai.
\newblock A fast and simple randomized parallel algorithm for the maximal independent set problem.
\newblock {\em Journal of Algorithms}, 7(4):567--583, 1986.

\bibitem{bora2018ambientgan}
A.~Bora, E.~Price, and A.~G. Dimakis.
\newblock {AmbientGAN}: Generative models from lossy measurements.
\newblock In {\em International Conference on Learning Representations (ICLR)}, 2018.

\bibitem{deans2007radon}
S.~R. Deans.
\newblock {\em The Radon Transform and Some of Its Applications}.
\newblock Dover Publications, Mineola, NY, 2007.

\bibitem{goodfellow2014generative}
I.~Goodfellow, J.~Pouget-Abadie, M.~Mirza, B.~Xu, D.~Warde-Farley, S.~Ozair, A.~Courville, and Y.~Bengio.
\newblock Generative adversarial nets.
\newblock In {\em Advances in Neural Information Processing Systems (NeurIPS)}, volume~27, 2014.

\bibitem{karras2020ada}
T.~Karras, M.~Aittala, J.~Hellsten, S.~Laine, J.~Lehtinen, and T.~Aila.
\newblock Training generative adversarial networks with limited data.
\newblock In {\em Advances in Neural Information Processing Systems (NeurIPS)}, volume~33, 2020.

\bibitem{katsevich2015covariance}
E.~Katsevich, A.~Katsevich, and A.~Singer.
\newblock Covariance matrix estimation for the cryo-{EM} heterogeneity problem.
\newblock {\em SIAM Journal on Imaging Sciences}, 8(1):126--185, 2015.

\bibitem{li2019misgan}
S.~C.-X. Li, B.~Jiang, and B.~Marlin.
\newblock {MisGAN}: Learning from incomplete data with generative adversarial networks.
\newblock In {\em International Conference on Learning Representations (ICLR)}, 2019.

\bibitem{macwilliams1977codes}
F.~J. MacWilliams and N.~J.~A. Sloane.
\newblock {\em The Theory of Error-Correcting Codes}, volume~16 of {\em North-Holland Mathematical Library}.
\newblock North-Holland, Amsterdam, 1977.

\bibitem{odonnell2014analysis}
R.~O'Donnell.
\newblock {\em Analysis of Boolean Functions}.
\newblock Cambridge University Press, Cambridge, 2014.

\bibitem{panaretos2009tomographic}
V.~M. Panaretos.
\newblock On random tomography with unobservable projection angles.
\newblock {\em The Annals of Statistics}, 37(6A):3272--3306, 2009.

\bibitem{yun2025lowdose}
H.~Yun, A.~Caponera, and V.~M. Panaretos.
\newblock Low-dose tomography of random fields and the problem of continuous heterogeneity.
\newblock {\em arXiv preprint arXiv:2507.10220}, July 2025.

\end{thebibliography}
\end{document}